\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,array}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Local solubility of superelliptic stacky curves},
  pdfauthor={Axiom Math},
  pdfkeywords={Stacky curves, superelliptic equations, local solubility, local densities, binary forms, p-adic polynomials}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\directions}{\mathbb P^1(\Fp)}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sol}{\mathcal E}
\newcommand{\Rb}{\mathcal R}
\newcommand{\cl}[1]{\langle #1\rangle}
\newcommand{\dil}{\mathcal Q}
\DeclareMathOperator{\ac}{ac}
\DeclareMathOperator{\coef}{coef}

\title[Local solubility of superelliptic stacky curves]{Local solubility of superelliptic stacky curves}
\author{Axiom Math}

\begin{document}
\begin{abstract}
We prove that, for every prime $p$ and all positive integers $m$ and $n$, the probability that the superelliptic stacky curve $z^m=f(x,y)$ attached to a random binary form $f$ of degree $n$ over $\Z_p$ has a $\Z_p$-point is a rational number, given by an explicit finite recursion. Equivalently, it is the probability that $f$ takes an $m$th power value, possibly zero, at a pair of $p$-adic integers not both divisible by $p$, and it is also the density of integral binary forms with this property. We evaluate it for small exponents and degrees, recovering the density of locally soluble binary quartics found by Bhargava, Cremona and Fisher.
This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}\label{sec:intro}

The primitive solutions of a superelliptic equation $z^m=f(x,y)$, where $f$ is an integral binary form, correspond to the integral points of a stacky curve. Darmon and Granville proved that there are finitely many such solutions when $f$ has $r\ge3$ distinct simple roots and $m\ge\max(2,7-r)$; this follows from \cite[Theorem~1]{DG}. Bhargava and Poonen constructed a stacky curve of genus $1/2$ over $\Z$ with points over $\mathbb R$ and over every $\Z_p$ but no integral point, and proved that stacky curves of smaller genus satisfy the local-global principle for integral points \cite{BP}. For $m=2$ and forms of large odd degree with a fixed leading coefficient that is neither a square nor minus a square, Swaminathan showed that most such equations have no primitive integral solution, and that a positive proportion fail the Hasse principle \cite{Sw}.

Fix a prime $p$ and positive integers $m,n$, and put $d\coloneqq\gcd(m,n)$. Let $K\coloneqq\Q_p$, $A\coloneqq\Z_p$ and $U\coloneqq A^\times$. We identify a coefficient vector $(f_0,\ldots,f_n)\in A^{n+1}$ with the binary form $f(x,y)=\sum_{i=0}^nf_ix^iy^{n-i}$. The \emph{superelliptic stacky curve} attached to $f$ and $m$ is the quotient stack over $A$ given by
\[
 \mathcal Y_{f}\coloneqq\bigl[\{(x,y,z): z^m=f(x,y),\ (x,y)\ne(0,0)\}\,/\,\mathbb G_m\bigr]
\]
where $u\in\mathbb G_m$ acts by $(u^{m/d}x,u^{m/d}y,u^{n/d}z)$ and the open condition is imposed fiberwise. For $f$ of nonzero discriminant its generic fiber is a stacky curve in the sense of \cite{BP}, namely the $(m/d)$th root stack of the curve $w^d=f(x,y)$ in the weighted projective plane with weights $1,1,n/d$, along the divisor $w=0$. For $d=1$ its coarse space is the projective line, and for $m\mid n$ it is the curve $z^m=f(x,y)$ itself.

A pair $(x,y)\in A^2$ is \emph{primitive} if $x\in U$ or $y\in U$. Every $\mathbb G_m$-torsor over $A$ is trivial, so $\mathcal Y_f$ has an $A$-point exactly when
\begin{equation}\label{eq:primitive}
 z^m=f(x,y),\qquad (x,y)\in A^2\text{ primitive},\qquad z\in A
\end{equation}
has a solution. Let $\sol\subseteq A^{n+1}$ be the set of such $f$, let $\mu$ be the Haar probability measure on $A^{n+1}$, and put $\rho_{m,n}(p)\coloneqq\mu(\sol)$. This paper computes $\rho_{m,n}(p)$, the probability that a random superelliptic stacky curve over $\Z_p$ has a $\Z_p$-point, for all $m$, $n$ and $p$. We also show that it equals the density of integral forms in boxes,
\begin{equation}\label{eq:box}
 \rho_{m,n}(p)=\lim_{X\to\infty}\frac{\#\bigl(\sol\cap([-X,X]\cap\Z)^{n+1}\bigr)}{(2X+1)^{n+1}}.
\end{equation}

Throughout we put $P\coloneqq p^{n+1}$ and $\varpi_k\coloneqq p^{-k(k+1)/2}$ for $k\ge1$, and we write $v$ for the valuation on $K$, normalized by $v(p)=1$, with $v(0)=+\infty$.

\subsection{Coprime exponent and degree}
We first state the result for coprime $m$ and $n$, where only valuations matter. For a nonzero binary form $F$ of degree $n$ over $\Fp$ and a point $\xi\in\directions$, let $\operatorname{ord}_\xi(F)$ be the multiplicity of $\xi$ as a root of $F$, which is zero when $F(\xi)\ne0$.

For a formal variable $q$ we write $\coef_{q^j}$ for the coefficient of $q^j$ in a power series, and we put
\[
 \mathcal N(q)\coloneqq\frac{(1-q)^p}{1-pq}.
\]
Thus $\coef_{q^j}\mathcal N(q)$ is the number of monic polynomials of degree $j$ over $\Fp$ without roots in $\Fp$.

The \emph{disk factors} are rational numbers $B_h(e)$, for $0\le h\le n$ and $e\in\Z/m\Z$, defined by induction on $h$. First, $B_0(e)\coloneqq\ind_{e\ne0}$ and $B_1(e)\coloneqq0$. For $2\le h\le n$, assume that $B_i$ is defined for $i<h$, and put
\begin{equation}\label{eq:truncation}
\begin{aligned}
 \Lambda_{j,<h}(e)&\coloneqq\coef_{q^j}\,\mathcal N(q)\Bigl(\sum_{i=0}^{h-1}B_i(e)q^i\Bigr)^{p},\\
 \Theta_h(e)&\coloneqq(p-1)\sum_{k=1}^{h-1}\varpi_k\sum_{j=0}^{k-1}\Lambda_{j,<h}(e+k)+\varpi_h\Lambda_{h,<h}(e+h).
\end{aligned}
\end{equation}
Let $\varepsilon_{h,j}(e)$ be $1$ if $e+ih\ne0$ in $\Z/m\Z$ for all $1\le i\le j$, and $0$ otherwise, and define
\begin{equation}\label{eq:Bh}
 B_h(e)\coloneqq\sum_{j=0}^{\infty}(p\varpi_h)^j\,\varepsilon_{h,j}(e)\,\Theta_h(e+jh).
\end{equation}
Since $p\varpi_h\le p^{-2}$, this is a finite sum when some $e+ih$ vanishes and a sum of geometric series otherwise. Finally put $L_e(q)\coloneqq\sum_{h=0}^nB_h(e)q^h$. For $0\le e<m$, where $e$ is read in $\Z/m\Z$ as the argument of $B_h$, we define the sum
\begin{equation}\label{eq:Dcop}
 \mathcal D_e\coloneqq\sum_{F\ne0}\ \prod_{\xi\in\directions}B_{\operatorname{ord}_\xi(F)}(e)=(p-1)\coef_{q^n}\mathcal N(q)L_e(q)^{p+1},
\end{equation}
where $F$ runs through the nonzero binary forms of degree $n$ over $\Fp$. The two expressions agree by a count of polynomials over $\Fp$ according to the multiplicities of their roots.

\begin{maintheorem}\label{thm:A}
Let $p$ be a prime and let $m,n$ be coprime positive integers. Then
\begin{equation}\label{eq:densityA}
 \rho_{m,n}(p)=1-\frac{1}{P^m-1}\sum_{e=0}^{m-1}P^{m-1-e}\mathcal D_e.
\end{equation}
In particular $\rho_{m,n}(p)$ is rational, and it satisfies~\eqref{eq:box}.
\end{maintheorem}

The disk factor $B_h(e)$ is the probability that a monic polynomial of degree $h$, with lower coefficients independent and uniform in $p\Z_p$, takes on $p\Z_p$ no value that is zero or has valuation congruent to $-e$ modulo $m$. The product over $\xi$ is the probability that $z^m=p^eg(x,y)$ has no primitive solution, for a lift $g$ of $F$ whose coefficients are independent and Haar distributed in their residue classes. Theorem~\ref{thm:A} holds, with the same proof, whenever $\gcd(d,p(p-1))=1$.

For example, let $m=2$ and $n=3$. Then $\mathcal D_0=0$, and only the reductions with no root in $\directions$ or with a triple root contribute to $\mathcal D_1$. Theorem~\ref{thm:A} gives
\begin{equation}\label{eq:cubic}
 \rho_{2,3}(p)=1-\frac{(p-1)(p^4+3)}{3p^3(p^2+1)(p^4+1)},
\end{equation}
so that $\rho_{2,3}(2)=2021/2040$ and $\rho_{2,3}(3)=5521/5535$.

\subsection{The general case}
For general $m$ and $n$ the unit part of a value also matters. We define the objects needed to state the result, one at a time.

Write $d=p^sd_0$ with $p\nmid d_0$, and define the \emph{unit precision}
\begin{equation}\label{eq:precision}
 b\coloneqq\begin{cases}1,& s=0,\\ s+1,& s\ge1\text{ and }p\text{ odd},\\ s+2,& s\ge1\text{ and }p=2.\end{cases}
\end{equation}
Put $\Rb\coloneqq A/p^bA$. We write $[\,\cdot\,]$ for reduction modulo $p^b$ and a bar for reduction modulo $p$.

Let $\Gamma\coloneqq\Rb^\times/(\Rb^\times)^d$, and write $\cl u\in\Gamma$ for the class of a unit $u$ of $A$ or of $\Rb$. Write $\ac(\theta)\coloneqq p^{-v(\theta)}\theta$ for the unit part of $\theta\in K^\times$. A nonzero $\theta\in A$ is \emph{admissible} for a shift $e\in\Z/m\Z$ and a class $\chi\in\Gamma$ if
\begin{equation}\label{eq:admissible}
 e+v(\theta)\equiv0\pmod m\qquad\text{and}\qquad \chi\cl{\ac(\theta)}=1.
\end{equation}
A \emph{uniform lift} of a class of $A$ modulo a power of $p$ is a random element of that class with the normalized Haar law.

\begin{definition}\label{def:state}
A \emph{disk state} is a quadruple $\sigma=(h,C,M,e)$, where $0\le h\le n$, $C\in\Rb[T]$ is monic of degree $h$ with $\bar C=T^h$, $M\colon p\Rb\to\Gamma$ is a function, called the \emph{table} of $\sigma$, and $e\in\Z/m\Z$. Let $H\in A[T]$ be monic of degree $h$ with $[H]=C$, whose lower coefficients are independent uniform lifts of those of $C$. The \emph{failure probability} $B(\sigma)$ is the probability that there is no $t\in pA$ at which $H(t)=0$ or $H(t)$ is admissible for $e$ and $M([t])$.
\end{definition}

Disk states arise from polynomials over $\Rb$. Let $Q\in\Rb[T]$ with $\bar Q\ne0$ and $\deg\bar Q\le n$, let $J\colon\Rb\to\Gamma$ be a function, and let $E\in\Z/m\Z$. For $a\in\{0,\ldots,p-1\}$, identified with its images in $\Fp$ and in $\Rb$, let $h\le n$ be the multiplicity of $a$ as a root of $\bar Q$. By Hensel's lemma there is a unique factorization
\begin{equation}\label{eq:splitting}
 Q(a+T)=G(T)W(T)
\end{equation}
over $\Rb$ with $G$ monic of degree $h$, $\bar G=T^h$, $\bar W(0)\ne0$ and $\deg W\le\deg Q-h$. We define a disk state and a product of failure probabilities by
\begin{equation}\label{eq:diskstate}
 \sigma_a(Q,J,E)\coloneqq\bigl(h,\,G,\,t\mapsto J(a+t)\cl{W(t)},\,E\bigr),
 \qquad
 \Phi(Q,J,E)\coloneqq\prod_{a=0}^{p-1}B\bigl(\sigma_a(Q,J,E)\bigr).
\end{equation}
Here $W(t)$ is a unit because $t\in p\Rb$.

For a binary form $g$ of degree $n$ over $\Rb$ with $\bar g\ne0$, we attach to each $\xi\in\directions$ a disk state, defined by
\begin{equation}\label{eq:projstates}
 \sigma_{(a:1)}(g,e)\coloneqq\sigma_a\bigl(g(T,1),1,e\bigr),\qquad
 \sigma_{(1:0)}(g,e)\coloneqq\sigma_0\bigl(g(1,T),1,e\bigr),
\end{equation}
where $1$ is the constant function with value $1\in\Gamma$. For $e\in\Z/m\Z$, represented by $0\le e<m$, we define the sum
\begin{equation}\label{eq:De}
 D_e\coloneqq p^{-(b-1)(n+1)}\sum_{g}\ \prod_{\xi\in\directions}B\bigl(\sigma_\xi(g,e)\bigr),
\end{equation}
where $g$ runs through the binary forms of degree $n$ over $\Rb$ with $\bar g\ne0$.

Finally, let $\sigma=(h,C,M,e)$ be a disk state with $h\ge2$ and write $C=\sum_{i=0}^hC_iT^i$. For $1\le k\le h$ let $\dil_k(C)$ be the set of $Q=\sum_{i=0}^hQ_iT^i\in\Rb[T]$ with $\bar Q\ne0$ and
\begin{equation}\label{eq:dilset}
 p^{k-i}Q_i=C_i\quad(0\le i<k),\qquad Q_i=p^{i-k}C_i\quad(k\le i\le h),
\end{equation}
all equations taken in $\Rb$. Let $M_p\colon\Rb\to\Gamma$ be the function $x\mapsto M(px)$.

\begin{maintheorem}\label{thm:B}
Let $p$ be a prime and let $m,n$ be positive integers.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The density is
\begin{equation}\label{eq:density}
 \rho_{m,n}(p)=1-\frac{1}{P^m-1}\sum_{e=0}^{m-1}P^{m-1-e}D_e.
\end{equation}
It is rational, and it satisfies~\eqref{eq:box}.
\item Let $\sigma=(h,C,M,e)$ be a disk state. If $h=0$, then $B(\sigma)=0$ when $e=0$ and $M$ takes the value $1$, and $B(\sigma)=1$ otherwise. If $h=1$, then $B(\sigma)=0$. If $h\ge2$, then
\begin{equation}\label{eq:recursion}
 B(h,C,M,e)=\sum_{k=1}^h\varpi_k\sum_{Q\in\dil_k(C)}\Phi(Q,M_p,e+k),
\end{equation}
and every disk state on the right has degree at most $h$. For each $h\ge2$ these equations for the finitely many states of degree $h$ form a linear system, with coefficients determined by the states of lower degree, and it has a unique solution.
\end{enumerate}
\end{maintheorem}

Solving these systems in order of increasing degree determines every $B(\sigma)$, and then~\eqref{eq:De} and~\eqref{eq:density} give $\rho_{m,n}(p)$. When $d=1$, the unit precision is $b=1$, the group $\Gamma$ is trivial, $D_e=\mathcal D_e$, and Theorem~\ref{thm:B} reduces to Theorem~\ref{thm:A}.

\subsection{Values}
Tables~\ref{tab:coprime} and~\ref{tab:values} list $\rho_{m,n}(p)$ for small $m$ and $n$ at $p=2,3,5,7$, computed in exact rational arithmetic by a program that implements Theorems~\ref{thm:A} and~\ref{thm:B} and is included with this paper as an ancillary file. The densities tend to $1$ quickly as $p$ grows, since a form can fail only if its reduction modulo $p$ has no simple root in $\directions$. For $m=2$ and $n=4$ the values of $\rho_{2,4}(p)$ are those found by Bhargava, Cremona and Fisher \cite[Theorem~1]{BCF}, and Table~\ref{tab:values} also covers the intermediate case $1<d<m$ of $(m,n)=(4,2)$.

\begin{table}[tp]
\caption{Values of $\rho_{m,n}(p)$ for coprime $m$ and $n$, to ten decimal places. The exact rational values are listed in the ancillary files.}\label{tab:coprime}
\small
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}c cccc@{}}
$(m,n)$ & $p=2$ & $p=3$ & $p=5$ & $p=7$\\ \hline
$(2,1)$ & $1.0000000000$ & $1.0000000000$ & $1.0000000000$ & $1.0000000000$\\
$(2,3)$ & $0.9906862745$ & $0.9974706414$ & $0.9995884329$ & $0.9998832848$\\
$(2,5)$ & $0.9975852316$ & $0.9997090998$ & $0.9999828592$ & $0.9999974983$\\
$(2,7)$ & $0.9978281417$ & $0.9999676648$ & $0.9999993141$ & $0.9999999489$\\
$(3,1)$ & $1.0000000000$ & $1.0000000000$ & $1.0000000000$ & $1.0000000000$\\
$(3,2)$ & $0.9574363992$ & $0.9840726816$ & $0.9961893418$ & $0.9985760931$\\
$(3,4)$ & $0.9921143329$ & $0.9987294916$ & $0.9998904357$ & $0.9999789612$\\
$(3,5)$ & $0.9960662346$ & $0.9995868387$ & $0.9999788920$ & $0.9999971077$\\
$(4,1)$ & $1.0000000000$ & $1.0000000000$ & $1.0000000000$ & $1.0000000000$\\
$(4,3)$ & $0.9839328926$ & $0.9966174011$ & $0.9995385466$ & $0.9998760964$\\
$(5,2)$ & $0.9424745170$ & $0.9817692736$ & $0.9960075734$ & $0.9985429642$\\
$(5,3)$ & $0.9834284434$ & $0.9966025593$ & $0.9995383856$ & $0.9998760884$\\
\end{tabular}
\end{table}

\begin{table}[tp]
\caption{Values of $\rho_{m,n}(p)$ for $\gcd(m,n)>1$, to ten decimal places. The exact rational values are listed in the ancillary files.}\label{tab:values}
\small
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}c cccc@{}}
$(m,n)$ & $p=2$ & $p=3$ & $p=5$ & $p=7$\\ \hline
$(2,2)$ & $0.8333333333$ & $0.8750000000$ & $0.9166666667$ & $0.9375000000$\\
$(2,4)$ & $0.9412508154$ & $0.9608080988$ & $0.9836877570$ & $0.9911672996$\\
$(2,6)$ & $0.9713553834$ & $0.9708742729$ & $0.9930591044$ & $0.9980254142$\\
$(3,3)$ & $0.9851510497$ & $0.9754487936$ & $0.9995404162$ & $0.9882184934$\\
$(3,6)$ & $0.9954959796$ & $0.9905811057$ & $0.9999957500$ & $0.9847279600$\\
$(4,2)$ & $0.8100961538$ & $0.8541861734$ & $0.9083335579$ & $0.9330357256$\\
$(4,4)$ & $0.9051429400$ & $0.9554351329$ & $0.9247212054$ & $0.9905983729$\\
\end{tabular}
\end{table}

\subsection{Method of proof}
On each residue disk of $\directions$ a form has one lifted factor belonging to the root of its reduction there, and its other factors are units. When $d=1$ only valuations matter, so the conditional failure probability is a product of disk factors depending on the root multiplicity and on the valuation of the content of $f$ modulo $m$. Evaluating a root factor at $pT$ and dividing by the largest possible power of $p$ lowers the multiplicity unless the reduction is again a pure power, and this gives the recursion for $B_h(e)$.

When $d>1$ a value qualifies only if its unit part lies in $U^d$, which depends on the unit part modulo $p^b$. On a root disk the unit factor $W$ of~\eqref{eq:splitting} then affects the test, and the disk probabilities no longer multiply. We record the classes of the values of $W$ in the table of a disk state and condition on the coefficients modulo $p^b$, after which the root factors are independent again. A factorization lemma for lifts keeps this independence after the substitution $T\mapsto pT$ and at infinity. The constant coefficient of the polynomial $H$ of a disk state is uniform beyond its first $b$ digits, and this makes each linear system nonsingular.

\subsection{Prior work}
When $m\mid n$, a primitive solution is the same as a $\Q_p$-point on the curve $z^m=f(x,y)$ in the weighted projective plane, so \cite[Theorem~1]{BCF} and \cite[Theorem~C]{BK} compute densities of this kind. For binary quadratic forms, Swaminathan computed the densities of the root stacks $\sqrt[m]{(\mathbb P^1,\mathcal O(2),f)}$, which for odd $m$ are the superelliptic stacky curves above \cite[Theorem~11.1 and \S11.1]{SwHex}. Keyes and Kobin showed that the density of primitive $p$-adic solubility of generalized Fermat equations is one of finitely many rational functions of $p$ for all but finitely many $p$ \cite[Theorem~1.2]{KK}. The analysis of $H(pT)$ extends that of Bhargava, Cremona, Fisher and Gajovi\'c for roots of random polynomials \cite[Lemmas~2.8, 2.9 and 3.5]{BCFG}. Rationality for fixed $p$ also follows from the theory of $p$-adic integration of Denef \cite{Denef}, in the form of Cluckers and Halupczok \cite[Corollary~2.4]{CH}.

Beneish and Keyes computed $\rho_{3,6}(p)$ as rational functions $R_1(p)$ for $p\equiv1\pmod3$ with $p>43$ and $R_2(p)$ for $p\equiv2\pmod3$ with $p>2$, and separately at the remaining primes \cite[Theorem~C]{BK}. Our values agree with $R_2(5)$ and $R_2(11)$ and differ from theirs at $p=2,3,7,13$.

\subsection{Organization}
Section~\ref{sec:local} treats primitive representatives, the unit precision, integer boxes and the content. Section~\ref{sec:lifting} proves the factorization lemma. Sections~\ref{sec:products} and~\ref{sec:dilation} prove Theorem~\ref{thm:B}, and Section~\ref{sec:coprime} deduces Theorem~\ref{thm:A}. Section~\ref{sec:examples} describes the computations, the comparison with \cite{BCF} and \cite{BK}, and two examples.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Primitive values and the distribution of the content}\label{sec:local}

We separate the choice of a primitive representative from the common power of $p$ in the coefficients. The former affects only the unit part of a value, the latter only its valuation.

\subsection{The unit condition}
We begin with the form of Hensel's lemma used throughout.

\begin{lemma}\label{lem:newton}
Let $V\in A[T]$ and $t\in A$. If $\tau\coloneqq v(V'(t))$ is finite and $v(V(t))>2\tau$, then $V$ has a zero in $t+p^{\tau+1}A$.
\end{lemma}

\begin{proof}
Unless $t$ is already a zero, put $t_1\coloneqq t-V(t)/V'(t)$. The Newton correction $t_1-t$ has valuation $\omega\coloneqq v(V(t))-\tau>\tau$. Expanding at $t$ over $A$, we obtain
\[
 v(V(t_1))\ge 2\omega,\qquad
 v\bigl(V'(t_1)-V'(t)\bigr)\ge \omega.
\]
The valuation of the derivative remains $\tau$, so the next correction, if needed, has valuation at least $2\omega-\tau>\omega$. All iterates lie in $t+p^{\tau+1}A$. If none is a zero, the successive corrections tend to zero and the iterates converge by completeness. The first inequality gives a zero at the limit by continuity.
\end{proof}

At the precision $b$ of~\eqref{eq:precision}, membership in $U^d$ can be read off from the residue modulo $p^b$.

\begin{lemma}\label{lem:unitprecision}
We have $1+p^bA\subseteq U^d$. Consequently a unit lies in $U^d$ precisely when its class $\cl u\in\Gamma$ is trivial, and reduction induces an isomorphism $U/U^d\cong\Gamma$.
\end{lemma}

\begin{proof}
For $y\in1+pA$, Lemma~\ref{lem:newton} applied to $T^{d_0}-y$ at $1$ gives a $d_0$th root of $y$, since the derivative $d_0$ is a unit. This proves the case $s=0$, where $b=1$ and $d=d_0$.

Suppose $s\ge1$, so that $b-s$ equals $1$ for odd $p$ and $2$ for $p=2$. For $j\ge b-s$ and $u\in A$ the binomial theorem gives
\begin{equation}\label{eq:pthpower}
 (1+p^ju)^p\equiv1+p^{j+1}u\pmod{p^{j+2}}.
\end{equation}
Indeed, the terms of index $2\le i\le p-1$ have valuation at least $1+2j\ge j+2$, and the last term has valuation $pj\ge j+2$ because $j(p-1)\ge2$.

We claim that for $j_0\ge b-s$ every $y\in1+p^{j_0+1}A$ is the $p$th power of an element of $1+p^{j_0}A$. Put $x_0=1$. Given $x_i\in1+p^{j_0}A$ with $x_i^p\equiv y\pmod{p^{j_0+1+i}}$, write $yx_i^{-p}=1+p^{j_0+1+i}u_i$ and set $x_{i+1}\coloneqq x_i(1+p^{j_0+i}u_i)$. By~\eqref{eq:pthpower} with $j=j_0+i$ we have $x_{i+1}^p\equiv y\pmod{p^{j_0+2+i}}$. The sequence converges to an element $x\in1+p^{j_0}A$ with $x^p=y$, proving the claim.

Applying the claim with $j_0=b-1,b-2,\ldots,b-s$ shows that every $y\in1+p^bA$ is the $p^s$th power of some $x\in1+p^{b-s}A$. By the first paragraph $x$ is a $d_0$th power, so $y\in U^d$. Finally, if $\cl u=1$, then $u$ is congruent modulo $p^b$ to $u_0^d$ for some unit $u_0$, and $uu_0^{-d}\in1+p^bA\subseteq U^d$. The converse is clear. Reduction maps $U$ onto $\Rb^\times$ with kernel $1+p^bA\subseteq U^d$, which gives the isomorphism.
\end{proof}

Every primitive pair is a unit multiple of a unique pair on one of two disjoint charts.

\begin{lemma}\label{lem:charts}
Let $c\ge0$ be an integer and let $g$ be a binary form of degree $n$ over $A$. The equation $z^m=p^c g(x,y)$ has a solution as in~\eqref{eq:primitive} if and only if there is a pair
\begin{equation}\label{eq:charts}
 (x_0,y_0)=(t,1),\quad t\in A,\qquad\text{or}\qquad (x_0,y_0)=(1,t),\quad t\in pA,
\end{equation}
at which $g(x_0,y_0)$ is zero or admissible for the shift $c\bmod m$ and the class $1\in\Gamma$.
\end{lemma}

\begin{proof}
If $y$ is a unit, divide the pair by $y$. Otherwise $x$ is a unit and division by $x$ gives the second chart. In both cases this determines the expression $(x,y)=u(x_0,y_0)$ uniquely, with $u\in U$. A zero of $g$ gives $z=0$. At every other point, writing $\theta\coloneqq g(x_0,y_0)$, we have
\[
 p^c g(ux_0,uy_0)=p^{c+v(\theta)}u^n\ac(\theta).
\]
The exponent of $p$ is nonnegative and must be divisible by $m$. Some choice of $u$ makes the unit factor an $m$th power exactly when $\ac(\theta)\in U^m U^n$. This subgroup equals $U^d$, because both exponents are multiples of $d$ and B\'ezout's identity expresses $d$ as an integral linear combination of them. Given both conditions, multiply a unit $m$th root of $u^n\ac(\theta)$ by $p^{(c+v(\theta))/m}$ to obtain $z$. Lemma~\ref{lem:unitprecision} identifies the condition $\ac(\theta)\in U^d$ with $\cl{\ac(\theta)}=1$.
\end{proof}

\subsection{From Haar measure to integer boxes}
A solution persists under small changes of the coefficients when $z\ne0$, by varying $z$ alone, and at a simple zero of the form, by varying the chart coordinate.

\begin{lemma}\label{lem:boundary}
The set $\sol$ is closed in $A^{n+1}$ and its boundary has measure zero. Its measure equals the integer-box limit~\eqref{eq:box}.
\end{lemma}

\begin{proof}
The primitive pairs form an open and closed subset of $A^2$. Thus the set of $(f,x,y,z)$ satisfying~\eqref{eq:primitive} is closed in the compact space $A^{n+1}\times A^3$, and its projection $\sol$ is compact, hence closed.

Suppose $f\in\sol$ has a solution with $z\ne0$. Keep $x$ and $y$ fixed. Then every form $f'$ sufficiently close to $f$ satisfies
\[
 v\bigl(z^m-f'(x,y)\bigr)>2v(mz^{m-1}),
\]
since the left side tends to infinity and the right side is finite. Applying Lemma~\ref{lem:newton} to $T^m-f'(x,y)$ at $z$ shows that $f$ is interior to $\sol$.

Now suppose $z=0$. By Lemma~\ref{lem:charts} one of the polynomials $V=f(T,1)$ and $V=f(1,T)$ has a zero $t$ in its chart domain. If $\tau\coloneqq v(V'(t))$ is finite, then every sufficiently small coefficient perturbation $\widetilde V$ satisfies
\[
 v(\widetilde V'(t))=\tau,\qquad v(\widetilde V(t))>2\tau.
\]
By Lemma~\ref{lem:newton} the perturbed polynomial has a zero congruent to $t$ modulo $p$, still in the same chart domain. This again puts $f$ in the interior. Since $\sol$ is closed, every boundary form therefore has a multiple zero on at least one chart.

For each choice of $V$ consider the $K$-linear map
\begin{equation}\label{eq:determinant}
 K[T]_{<n-1}\oplus K[T]_{<n}\longrightarrow K[T]_{<2n-1},
 \qquad (\phi,\psi)\longmapsto \phi V+\psi V',
\end{equation}
where the subscript is a strict degree bound and $K[T]_{<0}=\{0\}$. Both spaces have dimension $2n-1$. At a common zero of $V$ and $V'$, every polynomial in the image vanishes. The image then lies in the proper kernel of evaluation, even when $\deg V<n$. In the monomial bases the determinant is a polynomial in the coefficients of $f$. It is nonzero as a polynomial because on either chart we may take $V=T^n-1$. In characteristic zero this $V$ is coprime to $V'$, so $\phi V+\psi V'=0$ implies $V\mid \psi$. The degree bound forces $\psi=0$ and then $\phi=0$.

The zero set in a power of $A$ of a nonzero polynomial over $K$ has Haar measure zero. In one variable it is finite. In more variables choose a nonzero coefficient when the polynomial is written in its last variable. By induction this coefficient vanishes on a null set of the other variables. All fibers outside that set are finite, so integration gives the assertion. Applied to the two determinants in~\eqref{eq:determinant}, this proves that $\partial\sol$ is null.

At any fixed depth $\ell$, counting each coordinate separately gives limiting frequency $p^{-\ell(n+1)}$ for every coefficient class modulo $p^\ell$ in the integer boxes. This is also the measure of the class. The unions of classes contained in $\sol$ increase with $\ell$ to its interior, while the unions of classes meeting $\sol$ decrease to its closure. For each $\ell$ the two frequencies bound that of $\sol$ from below and above, respectively. Their limiting measures agree because the boundary is null, proving the claimed limit.
\end{proof}

\subsection{Conditioning on the content}
For a nonzero form $f$ the valuation of its content is $c\coloneqq\min_i v(f_i)$. After division by $p^c$, its reduction $F$ is nonzero. By Lemma~\ref{lem:charts}, the contribution of $c$ to the solubility test depends only on its residue modulo $m$. For a nonzero binary form $F$ of degree $n$ over $\Fp$ and $e\in\Z/m\Z$, let $\delta_e(F)$ be the probability that a uniform lift $g$ of $F$ admits no primitive solution of $z^m=p^eg(x,y)$, where $e$ is represented by $0\le e<m$.

\begin{lemma}\label{lem:content}
The probability of failure is
\begin{equation}\label{eq:content}
 1-\rho_{m,n}(p)=\sum_{e=0}^{m-1}\frac{P^{m-1-e}}{P^m-1}\sum_{F\ne0}\delta_e(F).
\end{equation}
\end{lemma}

\begin{proof}
The zero form represents zero and has mass at most $P^{-\ell}$ for every $\ell$. For any other form write $g\coloneqq p^{-c}f$. Prescribing $c$ and $\bar g=F\ne0$ amounts to prescribing one coefficient class modulo $p^{c+1}$, of mass $P^{-(c+1)}$. All subsequent digits are independent and uniform, so $g$ is conditionally a uniform lift of $F$. By Lemma~\ref{lem:charts} the conditional failure probability is $\delta_e(F)$ for $e\equiv c\pmod m$, $0\le e<m$. For this fixed $F$ the total mass at residue $e$ is
\[
 \sum_{j\ge0}P^{-(e+jm+1)}
 =\frac{P^{-e-1}}{1-P^{-m}}=\frac{P^{m-1-e}}{P^m-1}.
\]
Multiplying by $\delta_e(F)$ and summing over $F\ne0$ and $e$ gives~\eqref{eq:content}.
\end{proof}

\section{Factorization of lifts}\label{sec:lifting}

For a uniform binary form we need the joint law of all lifted factors, including the factor at infinity. After a dilation some high coefficients are prescribed, and we need independence only among the monic factors.

\begin{lemma}\label{lem:lifting}
Let $N\ge0$ and $\ell\ge1$, and let $R\in\Fp[T]$ be nonzero of degree $r\le N$. Write
\[
 R=\alpha\prod_{j\in\mathcal J}R_j,\qquad \alpha\in\Fp^\times,
\]
where $\mathcal J$ is a finite index set and the $R_j$ are pairwise coprime monic polynomials of positive degrees $r_j$. Every $Q\in A[T]$ of degree at most $N$ reducing to $R$ has a unique factorization
\begin{equation}\label{eq:lifting}
 Q=G_\infty\prod_{j\in\mathcal J}G_j,\qquad
 \overline{G_\infty}=\alpha,\quad \deg G_\infty\le N-r,\quad
 \bar G_j=R_j,\quad G_j\text{ monic of degree }r_j.
\end{equation}
The same holds over $A/p^\ell A$, and the classes of the factors modulo $p^\ell$ depend only on the class of $Q$ modulo $p^\ell$. Fix such a class $Q_\ell$. The factors are distributed as follows.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Suppose the coefficients of $Q$ are independent uniform lifts of those of $Q_\ell$. Then the factors are independent uniform lifts of their classes modulo $p^\ell$, subject to the degree and leading coefficient conditions in~\eqref{eq:lifting}.
\item Suppose the coefficients of $Q$ of indices $r,\ldots,N$ are fixed compatibly with $Q_\ell$, and the lower coefficients are independent uniform lifts of those of $Q_\ell$. Then the factors $G_j$, $j\in\mathcal J$, have the same joint law as in \textup{(i)}.
\end{enumerate}
\end{lemma}

\begin{proof}
Starting with the given factors modulo $p$, suppose we have determined factors modulo $p^j$ for some $j\ge1$ whose product is congruent to $Q$. Choose representatives respecting the degree bounds and monicity. Correct $G_\infty$ by $p^j \Delta_\infty$ and $G_i$ by $p^j \Delta_i$. Modulo $p^{j+1}$ the change in the product is $p^j$ times the image under the following linear map over $\Fp$:
\begin{equation}\label{eq:digitmap}
 (\Delta_\infty,(\Delta_i)_i)\longmapsto \Delta_\infty\prod_i R_i+\alpha\sum_i \Delta_i\prod_{i'\ne i}R_{i'},
 \qquad \deg \Delta_\infty\le N-r,\quad \deg \Delta_i<r_i.
\end{equation}
Indeed every term involving two corrections is divisible by $p^{2j}$, hence by $p^{j+1}$. In the kernel, reduction modulo $R_i$ leaves just $\Delta_i$ times an invertible multiplier. Thus $R_i\mid \Delta_i$ and the degree bound gives $\Delta_i=0$. It follows that $\Delta_\infty=0$. The source has dimension $N-r+1+\sum_i r_i=N+1$, the dimension of the target space of polynomials of degree at most $N$. Hence this linear map is bijective.

The discrepancy between $Q$ and the current product, divided by $p^j$ and reduced modulo $p$, determines unique corrections. This proves existence and uniqueness modulo every power of $p$, and hence over $A$ by passing to the limit. It also shows that the factors modulo $p^\ell$ depend only on $Q$ modulo $p^\ell$.

Under the first law, for $j\ge\ell$ and conditional on all digits up to precision $p^j$, the discrepancy is uniform on the full target space. By bijectivity the correction digits for all factors are independent and uniform. The conditional law is the same at every choice of previous digits, proving~\textup{(i)}.

Under the second law, for $j\ge\ell$ the discrepancy is uniform on a translate of the space of polynomials of degree less than $r$. Reduction modulo the $R_i$ maps this space bijectively onto $\prod_i\Fp[T]/(R_i)$ by coprimality and equality of dimensions. Translation therefore leaves the residues independent and uniform. By~\eqref{eq:digitmap} each residue determines the corresponding $\Delta_i$ by an invertible multiplier. Again this law is independent of the previous digits, so iteration gives~\textup{(ii)}. When $r=0$ the product is empty and $G_\infty=Q$.
\end{proof}

Grouping the factors in~\eqref{eq:lifting} gives the factorization~\eqref{eq:splitting} used to define disk states.

\begin{corollary}\label{cor:splitting}
Let $Q\in\Rb[T]$ with $\bar Q\ne0$, let $a\in\{0,\ldots,p-1\}$, and let $h\ge0$ be the multiplicity of $a$ as a root of $\bar Q$. There is a unique factorization~\eqref{eq:splitting} over $\Rb$. For any lift $\widetilde Q\in A[T]$ of $Q$ of the same degree bound, the factor $G$ is the reduction of the translate by $a$ of the monic factor of $\widetilde Q$ lifting $(T-a)^h$ in~\eqref{eq:lifting}, and $W$ is the reduction of the translate of the product of the other factors.
\end{corollary}

\begin{proof}
Translation by $a$ is a bijection on polynomials of bounded degree at every precision, and it preserves monicity. Take the blocks $(T-a)^h$ and, if nonconstant, the monic part of $\bar Q/(T-a)^h$ in Lemma~\ref{lem:lifting} over $\Rb$. Grouping $G_\infty$ with the second block gives existence. Given any factorization~\eqref{eq:splitting}, factoring $W(T-a)$ by Lemma~\ref{lem:lifting} yields a factorization of $Q$ of the form~\eqref{eq:lifting}, so uniqueness in Lemma~\ref{lem:lifting} gives uniqueness of $G$ and $W$. The last assertion follows from uniqueness modulo $p^b$.
\end{proof}

\section{Products over residue disks}\label{sec:products}

We now show that, once the coefficients are fixed modulo $p^b$, the failure events on the residue disks are independent. This gives the affine product $\Phi$ of~\eqref{eq:diskstate} and the projective product in~\eqref{eq:De}, and proves the formula~\eqref{eq:density} of Theorem~\ref{thm:B}.

\subsection{Failure on a set of inputs}
For $S\in A[T]$, a set $\Omega\subseteq A$, a function $J\colon\Rb\to\Gamma$ and $E\in\Z/m\Z$, say that $S$ \emph{fails on $\Omega$ at $(J,E)$} if there is no $t\in\Omega$ at which $S(t)=0$ or $S(t)$ is admissible for $E$ and $J([t])$. Thus $B(h,C,M,e)$ is the probability that $H$ fails on $pA$ at $(t\mapsto M(t),e)$, where we regard $M$ as a function on $\Rb$ supported on $p\Rb$.

\begin{lemma}\label{lem:states}
The failure events in Definition~\ref{def:state} and in Lemmas~\ref{lem:affine} and~\ref{lem:projective} below are open in the space of coefficients, hence measurable. The failure probabilities of disk states of degrees $0$ and $1$ are as stated in Theorem~\ref{thm:B}.
\end{lemma}

\begin{proof}
Consider the set of pairs $(S,t)$, with $S$ in a compact space of coefficients and $t$ in a compact set of inputs, at which $S(t)=0$ or $S(t)$ is admissible. Its complement consists of pairs with $S(t)\ne0$ at which admissibility fails. Near such a pair the valuation of the value is constant, the class of its unit part is constant by Lemma~\ref{lem:unitprecision}, and the residue of the input modulo $p^b$ is constant. Thus the complement is open and the set itself is closed. Its projection to the coefficients is closed by compactness, and the failure event is its complement.

In degree zero $H=1$, whose value is a unit of valuation zero at every input. It is admissible at $t\in p\Rb$ precisely when $e=0$ and $M(t)=1$. In degree one $H=T+\beta_0$ with $\beta_0\in pA$, which vanishes at $-\beta_0\in pA$.
\end{proof}

\subsection{The affine product}
The next lemma is the heart of the argument. Here the hypothesis $N\le n$ ensures that every root multiplicity is at most $n$, so that~\eqref{eq:diskstate} is a disk state.

\begin{lemma}\label{lem:affine}
Let $N\le n$, let $Q_b\in\Rb[T]$ have degree at most $N$ with $\bar Q_b\ne0$, and let $Q\in A[T]$ be random of degree at most $N$ with either law of Lemma~\ref{lem:lifting} for $\ell=b$ and the class $Q_b$. For every $J\colon\Rb\to\Gamma$ and $E\in\Z/m\Z$, the probability that $Q$ fails on $A$ at $(J,E)$ is $\Phi(Q_b,J,E)$.
\end{lemma}

\begin{proof}
Let $r=\deg\bar Q_b$. In Lemma~\ref{lem:lifting}, with $N$ as given and $\ell=b$, take for the factors $R_j$ the powers $(T-a)^{h_a}$ at all distinct roots $a\in\{0,\ldots,p-1\}$ of $\bar Q_b$, of multiplicities $h_a\le r\le N\le n$, together with the remaining monic factor without roots in $\Fp$ if it is nonconstant.

Fix $a\in\{0,\ldots,p-1\}$ and write the inputs in $a+pA$ as $a+t$ with $t\in pA$. By Corollary~\ref{cor:splitting} we have $Q(a+T)=G_a(T)W_a(T)$, where $G_a$ is the translate of the factor lifting $(T-a)^{h_a}$, or $G_a=1$ at a nonroot, and $W_a$ is the translate of the product of the other factors. The classes $[G_a]$ and $[W_a]$ are the polynomials $G$ and $W$ of~\eqref{eq:splitting} for $Q_b$, and they are determined by $Q_b$. The factor $W_a$ takes unit values on $pA$, with class $\cl{W_a(t)}=\cl{[W_a]([t])}$. Multiplication by $W_a(t)$ preserves zeros and valuations and multiplies the class of the unit part by this class. Hence $Q$ fails on $a+pA$ at $(J,E)$ exactly when $G_a$ fails on $pA$ at $(t\mapsto J(a+t)\cl{[W_a](t)},E)$. This is the failure event of the disk state $\sigma_a(Q_b,J,E)$ for the random polynomial $G_a$.

By Lemma~\ref{lem:lifting}, under either law the factors $G_j$ lifting the powers $(T-a)^{h_a}$ are independent uniform lifts of their classes modulo $p^b$, with monicity enforced. Translation by $a$ and its inverse act on the lower coefficients of a monic polynomial by integral triangular changes, bijective at every precision, so each $G_a$ has the law of Definition~\ref{def:state}. At a nonroot the event is deterministic. Since $A$ is the disjoint union of the disks $a+pA$, the probability that $Q$ fails on $A$ is the product of the probabilities $B(\sigma_a(Q_b,J,E))$.
\end{proof}

\subsection{The projective product}
We include the second chart by reversing the factors.

\begin{lemma}\label{lem:projective}
Let $g$ be a uniform lift of a nonzero binary form $g_b$ of degree $n$ over $\Rb$, in the sense that its coefficients are independent uniform lifts of those of $g_b$. The probability that $g$ has no primitive pair at which its value is zero or admissible for $e$ and $1$ is
\[
 \prod_{\xi\in\directions}B\bigl(\sigma_\xi(g_b,e)\bigr).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:charts} it suffices to consider the pairs~\eqref{eq:charts}. Put $Q\coloneqq g(T,1)$, with $N=n$ and $R\coloneqq\bar g_b(T,1)$ of degree $r$. Factor $Q$ as in the proof of Lemma~\ref{lem:affine}, and write $h_\infty\coloneqq n-r$ and $u\coloneqq G_\infty(0)\in U$. Reversing the factors in~\eqref{eq:lifting} gives
\[
 g(1,T)=T^nQ(1/T)=H_\infty(T)\cdot u\prod_{j\in\mathcal J}\bigl(T^{r_j}G_j(1/T)\bigr),
\]
where $H_\infty(T)\coloneqq u^{-1}T^{h_\infty}G_\infty(1/T)$. Each parenthesis is a polynomial with constant term $1$, hence a unit on $pA$. The polynomial $H_\infty$ is monic of degree $h_\infty$ and reduces to $T^{h_\infty}$, because $\overline{G_\infty}$ is a nonzero constant. In particular $h_\infty$ is the multiplicity of $0$ as a root of $\bar g_b(1,T)$.

By Corollary~\ref{cor:splitting} applied to $g_b(1,T)$ at $a=0$, the classes of $H_\infty$ and of the complementary unit factor are the polynomials $G$ and $W$ of~\eqref{eq:splitting}. Thus, as in the proof of Lemma~\ref{lem:affine}, $g(1,T)$ fails on $pA$ at $(1,e)$ exactly when $H_\infty$ fails on $pA$ for the disk state $\sigma_{(1:0)}(g_b,e)$.

By Lemma~\ref{lem:lifting}\textup{(i)} the factor $G_\infty$ and the factors $G_j$, $j\in\mathcal J$, are independent uniform lifts of their classes. Conditional on $u$, the lower coefficients of $H_\infty$ are the remaining coefficients of $G_\infty$ divided by $u$. Multiplication by a unit permutes the lifts of a class at every precision, so these coefficients are independent uniform lifts of their classes, whatever the value of $u$. Hence $H_\infty$ has the law of Definition~\ref{def:state} and is independent of the $G_j$. The classes of all complementary factors on all disks are determined by $g_b$. The argument of Lemma~\ref{lem:affine} on the first chart, together with the independence of $H_\infty$, gives the product over all $\xi\in\directions$, including the case $h_\infty=0$, where the test at infinity is deterministic.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:density}]
A uniform lift of a nonzero form $F$ over $\Fp$ is a uniform lift of its class modulo $p^b$, and the $p^{(b-1)(n+1)}$ classes lifting $F$ are equally likely. By Lemmas~\ref{lem:charts} and~\ref{lem:projective}, averaging over these classes gives
\[
 \delta_e(F)=p^{-(b-1)(n+1)}\sum_{\bar g=F}\ \prod_{\xi\in\directions}B\bigl(\sigma_\xi(g,e)\bigr),
\]
where $g$ runs through the binary forms over $\Rb$ reducing to $F$. Summing over $F\ne0$ shows that $\sum_{F\ne0}\delta_e(F)=D_e$, and Lemma~\ref{lem:content} gives~\eqref{eq:density}.
\end{proof}

\section{Dilation of a disk}\label{sec:dilation}

We transfer the problem on $pA$ to one on $A$ by evaluating the polynomial of a disk state at $pT$ and dividing out the common power of $p$. This section completes the proof of Theorem~\ref{thm:B}.

\subsection{The law of the dilated polynomial}
Let $\sigma=(h,C,M,e)$ be a disk state with $h\ge2$, and let $H=\sum_{i=0}^h\beta_iT^i$, with $\beta_h=1$, be the random polynomial of Definition~\ref{def:state}. Thus $\beta_i$ is a uniform lift of $C_i\in p\Rb$ for $i<h$. Define
\begin{equation}\label{eq:kappa}
 k\coloneqq\min_{0\le i\le h}\bigl(i+v(\beta_i)\bigr),\qquad
 Q(T)\coloneqq p^{-k}H(pT).
\end{equation}
Since $\beta_i\in pA$ for $i<h$, we have $1\le k\le h$. The polynomial $Q$ has integral coefficients $p^{i-k}\beta_i$ and nonzero reduction.

\begin{lemma}\label{lem:dilweights}
The pair $(k,[Q])$ takes exactly the values $(k,Q_b)$ with $1\le k\le h$ and $Q_b\in\dil_k(C)$, each with probability $\varpi_k$. Let $r\coloneqq\deg\bar Q_b$. Then $r<k$ if $k<h$, and $Q$ is monic of degree $h$ if $k=h$. Conditional on $(k,[Q])=(k,Q_b)$, the coefficients of $Q$ of index less than $r$ are independent uniform lifts of those of $Q_b$, independent of the coefficients of index at least $r$.
\end{lemma}

\begin{proof}
Fix $k$ and $Q_b=\sum_iQ_{b,i}T^i\in\Rb[T]$ of degree at most $h$, and choose lifts $\widetilde Q_{b,i}\in A$. We claim that $(k,[Q])=(k,Q_b)$ holds exactly when $\bar Q_b\ne0$, the equations~\eqref{eq:dilset} hold, and
\begin{equation}\label{eq:digits}
 \beta_i\equiv p^{k-i}\widetilde Q_{b,i}\pmod{p^{b+k-i}}\qquad(0\le i<k).
\end{equation}
If $(k,[Q])=(k,Q_b)$, then $\beta_i=p^{k-i}Q_i$ with $Q_i\equiv\widetilde Q_{b,i}\pmod{p^b}$, which gives~\eqref{eq:digits}, and reducing modulo $p^b$ gives the first equations in~\eqref{eq:dilset}. For $i\ge k$ we have $[Q_i]=p^{i-k}[\beta_i]=p^{i-k}C_i$, which is the second set of equations, and $\bar Q_b\ne0$. Conversely, under these conditions every $i+v(\beta_i)$ is at least $k$, the polynomial $p^{-k}H(pT)$ is integral with class $Q_b$, and $\bar Q_b\ne0$ shows that the minimum in~\eqref{eq:kappa} is exactly $k$.

The conditions~\eqref{eq:digits} concern distinct independent coefficients. Given $\beta_i\equiv C_i\pmod{p^b}$, the congruence for index $i$ is consistent precisely when $p^{k-i}Q_{b,i}=C_i$ in $\Rb$, and then it prescribes $k-i$ further digits of $\beta_i$, which has conditional probability $p^{-(k-i)}$. Multiplying these probabilities over $i<k$ gives $\varpi_k$.

If $k<h$, then $Q_{b,k}=C_k$ and $Q_{b,i}=p^{i-k}C_i$ for $k<i\le h$ all lie in $p\Rb$, so $r<k$. If $k=h$, then $Q$ is monic of degree $h$. Conditional on~\eqref{eq:digits}, each $\beta_i$ with $i<k$ is uniform on the class of $p^{k-i}\widetilde Q_{b,i}$ modulo $p^{b+k-i}$, so $Q_i=p^{i-k}\beta_i$ is a uniform lift of $Q_{b,i}$. These are independent of each other and of the $\beta_i$ with $i\ge k$. Since $r\le k$, this proves the last assertion.
\end{proof}

\subsection{The recursion}
Evaluation at $pT$ shifts valuations by $k$ and leaves unit parts unchanged.

\begin{proposition}\label{prop:recursion}
For every disk state $\sigma=(h,C,M,e)$ with $h\ge2$, the identity~\eqref{eq:recursion} holds.
\end{proposition}

\begin{proof}
For $t\in A$ we have $H(pt)=p^kQ(t)$. Thus $H(pt)=0$ exactly when $Q(t)=0$, and otherwise $v(H(pt))=k+v(Q(t))$ and $\ac(H(pt))=\ac(Q(t))$. The table value at the input $pt$ is $M([pt])=M_p([t])$. Hence $H$ fails on $pA$ at $(M,e)$ exactly when $Q$ fails on $A$ at $(M_p,e+k)$.

Condition on $(k,[Q])=(k,Q_b)$, and further on the coefficients of $Q$ of index at least $r=\deg\bar Q_b$. By Lemma~\ref{lem:dilweights} the coefficients below $r$ remain independent uniform lifts of those of $Q_b$. This is the second law of Lemma~\ref{lem:lifting} with $N=h\le n$ and $\ell=b$. Lemma~\ref{lem:affine} shows that the conditional failure probability is $\Phi(Q_b,M_p,e+k)$, whatever the fixed coefficients. Averaging over these and summing over the pairs $(k,Q_b)$ with the weights of Lemma~\ref{lem:dilweights} gives~\eqref{eq:recursion}.
\end{proof}

The disk states $\sigma_a(Q,M_p,e+k)$ on the right of~\eqref{eq:recursion} have degree $h_a\le\deg\bar Q\le h$. A state of degree $h$ occurs only if $k=h$ and $\bar Q=(T-a)^h$ for some $a$. In that case $Q$ itself is the monic factor at $a$, so that $W=1$ in~\eqref{eq:splitting}, every other residue is a nonroot, and the state at $a$ is
\begin{equation}\label{eq:samedegree}
 \sigma_a(Q,M_p,e+h)=\bigl(h,\,Q(a+T),\,t\mapsto M(p(a+t)),\,e+h\bigr).
\end{equation}

\subsection{Returns to the same degree}
Fix $h\ge2$ and let $\mathcal S_h$ be the finite set of disk states of degree $h$. Separating the terms~\eqref{eq:samedegree}, the identities~\eqref{eq:recursion} for $\sigma\in\mathcal S_h$ take the form
\begin{equation}\label{eq:system}
 B(\sigma)=\eta_\sigma+\sum_{\sigma'\in\mathcal S_h}\kappa_{\sigma\sigma'}B(\sigma'),
\end{equation}
where $\eta_\sigma$ involves only states of degree less than $h$, and $\kappa_{\sigma\sigma'}$ is $\varpi_h$ times the sum, over the residues $a$ and the $Q\in\dil_h(C)$ with $\bar Q=(T-a)^h$ and state~\eqref{eq:samedegree} equal to $\sigma'$, of the product of the deterministic failure probabilities at the other residues. Write $\mathbf K_h$ for the matrix $(\kappa_{\sigma\sigma'})$ and $\|\cdot\|_\infty$ for the maximum absolute row sum. A single row sum of $\mathbf K_h$ can equal $1$. For instance, for $p=m=2$ and even $n$, so that $b=3$, take $h=2$, $C=T^2$ and $e=1$. Then the reduction of $p^{-2}H(pT)$ is always $T^2$, and $e+2\ne0$.

\begin{lemma}\label{lem:contraction}
For every $h\ge2$,
\begin{equation}\label{eq:contraction}
 \|\mathbf K_h^{\,b+1}\|_\infty\le p^{\,b-(h-1)(b+1)}\le p^{-1}.
\end{equation}
Consequently the system~\eqref{eq:system} has a unique solution.
\end{lemma}

\begin{proof}
Let $\sigma\in\mathcal S_h$ and let $H$ be its random polynomial. Call $H$ \emph{returning} if $k=h$ and $\bar Q=(T-a)^h$ for some $a\in\{0,\ldots,p-1\}$, and then put $H_1(T)\coloneqq p^{-h}H(p(a+T))=Q(a+T)$. For $\lambda\ge2$ define inductively that $H$ returns $\lambda$ times if it returns and $H_1$ returns $\lambda-1$ times. By Lemma~\ref{lem:dilweights} with $r=h$, conditional on the pair $(h,[Q])$ all lower coefficients of $Q$ are independent uniform lifts. Translation preserves this law, so conditional on this pair $H_1$ has the law of the state~\eqref{eq:samedegree}. Since every entry of $\mathbf K_h$ is at most the probability of the corresponding return, induction on $\lambda$ shows that the row sum of $\mathbf K_h^\lambda$ at $\sigma$ is at most the probability that $H$ returns $\lambda$ times.

If $H$ returns $\lambda$ times with residues $a_1,\ldots,a_\lambda$, then composing the substitutions gives
\[
 H(t_\lambda+p^\lambda T)=p^{h\lambda}H_\lambda(T),\qquad t_\lambda\coloneqq\sum_{j=1}^\lambda p^ja_j,
\]
with $H_\lambda$ integral. In particular $H(t_\lambda)\equiv0\pmod{p^{h\lambda}}$. There are $p^\lambda$ possible values of $t_\lambda$. For each of them, conditional on $\beta_1,\ldots,\beta_{h-1}$, the constant coefficient $\beta_0$ is uniform on a class modulo $p^b$, so the congruence has probability at most $p^{b-h\lambda}$. The union bound gives probability at most $p^{b-(h-1)\lambda}$ for $\lambda$ returns. Taking $\lambda=b+1$ and using $h\ge2$ proves~\eqref{eq:contraction}.

If $\mathbf K_hx=x$ for a vector $x$, then $x=\mathbf K_h^{\,b+1}x$, so $\|x\|_\infty\le p^{-1}\|x\|_\infty$ and $x=0$. Hence the identity minus $\mathbf K_h$ is invertible, and~\eqref{eq:system} has a unique solution.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The cases $h\le1$ are Lemma~\ref{lem:states}, and~\eqref{eq:recursion} is Proposition~\ref{prop:recursion}. The statement about the degrees on the right and the uniqueness of the solution follow from~\eqref{eq:samedegree} and Lemma~\ref{lem:contraction}. The failure probabilities themselves satisfy~\eqref{eq:system}, so they are its unique solution. By induction on $h$, the coefficients in~\eqref{eq:system} are rational and computed by finite sums, and so is the solution. This proves part~(ii). Part~(i) follows from the formula~\eqref{eq:density}, proved in Section~\ref{sec:products}, from the rationality of the $B(\sigma)$, and from Lemma~\ref{lem:boundary}.
\end{proof}

\section{Coprime exponent and degree}\label{sec:coprime}

We deduce Theorem~\ref{thm:A} from Theorem~\ref{thm:B}. We assume throughout this section that $\gcd(d,p(p-1))=1$, which holds in particular when $\gcd(m,n)=1$. Then $p\nmid d$, so $b=1$ and $\Rb=\Fp$, and $\Gamma=\Fp^\times/(\Fp^\times)^d$ is trivial because $\Fp^\times$ is cyclic of order $p-1$. Every disk state of degree $h$ is therefore of the form
\[
 \tau_h(e)\coloneqq(h,T^h,1,e).
\]
For nonzero $Q\in\Fp[T]$, write $\operatorname{ord}_a(Q)$ for the multiplicity of $a$ as a root of $Q$. The states in~\eqref{eq:diskstate} are $\sigma_a(Q,1,E)=\tau_{\operatorname{ord}_a(Q)}(E)$, so
\begin{equation}\label{eq:affinecoprime}
 \Phi(Q,1,E)=\prod_{a=0}^{p-1}B\bigl(\tau_{\operatorname{ord}_a(Q)}(E)\bigr).
\end{equation}

\subsection{Summing over reductions}
We sum products over reductions by recording each root multiplicity in a generating series. For a binary form $F\ne0$ we have
\[
 \operatorname{ord}_{(a:1)}(F)=\operatorname{ord}_a(F(T,1)),\qquad \operatorname{ord}_{(1:0)}(F)=n-\deg F(T,1).
\]

\begin{lemma}\label{lem:counts}
Let $c_0,\ldots,c_n$ be functions $\Z/m\Z\to\Q$, and put $c_E(q)\coloneqq\sum_{i=0}^nc_i(E)q^i$. For $0\le j\le n$ the sum of $\prod_{a=0}^{p-1}c_{\operatorname{ord}_a(Q)}(E)$ over all monic $Q\in\Fp[T]$ of degree $j$ is $\coef_{q^j}\mathcal N(q)c_E(q)^p$. Moreover,
\begin{equation}\label{eq:projectivecount}
 \sum_{F\ne0}\ \prod_{\xi\in\directions}c_{\operatorname{ord}_\xi(F)}(e)=(p-1)\coef_{q^n}\mathcal N(q)c_e(q)^{p+1},
\end{equation}
where $F$ runs through the nonzero binary forms of degree $n$ over $\Fp$.
\end{lemma}

\begin{proof}
The generating series for all monic polynomials by degree is $\sum_{j\ge0}p^jq^j=1/(1-pq)$. Extracting the full power of each linear factor leaves a unique monic polynomial without rational roots, possibly $1$. Dividing the series by one factor $1/(1-q)$ for each of the $p$ possible roots therefore gives $\mathcal N(q)$ for this remainder. To count with weights, we insert $c_E(q)$ in place of each geometric factor. Its constant term accounts for a nonroot. Through degree $n$ we obtain $\mathcal N(q)c_E(q)^p$, as claimed.

Every nonzero binary form corresponds to a unique nonzero $F(T,1)$ of degree $j\le n$. For each monic part there are $p-1$ leading scalars, and the multiplicity at infinity is $n-j$. Hence the left side of~\eqref{eq:projectivecount} is $(p-1)\sum_{j=0}^n\coef_{q^j}\mathcal N(q)c_e(q)^p\cdot c_{n-j}(e)$, which is the right side.
\end{proof}

\subsection{The disk factors}
We identify the failure probabilities with the numbers of~\eqref{eq:Bh}.

\begin{lemma}\label{lem:diskfactors}
For $0\le h\le n$ and $e\in\Z/m\Z$ we have $B(\tau_h(e))=B_h(e)$.
\end{lemma}

\begin{proof}
For $h\le1$ this is Theorem~\ref{thm:B}\textup{(ii)}, since the table of $\tau_0(e)$ takes the value $1$. Let $h\ge2$ and assume the assertion below $h$. Put $x(E)\coloneqq B(\tau_h(E))$. For $b=1$ and $C=T^h$, the equations~\eqref{eq:dilset} say that $\dil_k(T^h)$ consists of all nonzero polynomials of degree less than $k$ if $k<h$, and of all monic polynomials of degree $h$ if $k=h$. Since~\eqref{eq:affinecoprime} ignores nonzero scalars, the recursion~\eqref{eq:recursion} reads
\[
 x(e)=(p-1)\sum_{k=1}^{h-1}\varpi_k\sum_{j=0}^{k-1}\ \sum_{\deg Q=j}\Phi(Q,1,e+k)+\varpi_h\sum_{\deg Q=h}\Phi(Q,1,e+h),
\]
where $Q$ runs through monic polynomials. Apply Lemma~\ref{lem:counts} with $c_i=B_i$ for $i<h$, $c_h=x$ and $c_i=0$ for $i>h$. In degrees $j<h$ the resulting coefficient is $\Lambda_{j,<h}(E)$ of~\eqref{eq:truncation}. In degree $h$ it is $\Lambda_{h,<h}(E)$ plus the terms in which one of the $p$ factors supplies $x(E)q^h$ and the others supply constant terms, so it equals $\Lambda_{h,<h}(E)+p\,x(E)B_0(E)^{p-1}=\Lambda_{h,<h}(E)+p\ind_{E\ne0}x(E)$, because $p-1\ge1$. Hence
\begin{equation}\label{eq:correction}
 x(e)=\Theta_h(e)+p\varpi_h\ind_{e+h\ne0}\,x(e+h),\qquad e\in\Z/m\Z.
\end{equation}

The numbers $B_h(e)$ of~\eqref{eq:Bh} satisfy the same equations. Indeed, $\ind_{e+h\ne0}\varepsilon_{h,j}(e+h)=\varepsilon_{h,j+1}(e)$, so substituting~\eqref{eq:Bh} at $e+h$ into the right side of~\eqref{eq:correction} gives the series~\eqref{eq:Bh} at $e$. The linear map $x\mapsto(p\varpi_h\ind_{e+h\ne0}x(e+h))_e$ has maximum absolute row sum at most $p\varpi_h\le p^{-2}<1$, so~\eqref{eq:correction} has a unique solution, and $x=B_h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
For $b=1$ the forms $g$ in~\eqref{eq:De} are the nonzero binary forms $F$ over $\Fp$, and the state $\sigma_\xi(F,e)$ of~\eqref{eq:projstates} is $\tau_{\operatorname{ord}_\xi(F)}(e)$. By Lemma~\ref{lem:diskfactors}, the number $D_e$ of~\eqref{eq:De} is the sum in~\eqref{eq:Dcop}, and Lemma~\ref{lem:counts} with $c_i=B_i$ gives the second expression there. Thus $D_e=\mathcal D_e$. Theorem~\ref{thm:B}\textup{(i)} gives the density, its rationality and~\eqref{eq:box}. The probabilistic meaning of the products over $\xi$ is the formula for $\delta_e(F)$ in the proof of~\eqref{eq:density}.
\end{proof}

\subsection{Squares in odd degree}
For $m=2$ and $n$ odd the density is $\rho_{2,n}(p)=1-(P\mathcal D_0+\mathcal D_1)/(P^2-1)$. Modulo two, $e+ih$ equals $e$ for even $h$ and alternates between $e$ and $e+1$ for odd $h$, so the series~\eqref{eq:Bh} has at most two distinct terms:
\begin{equation}\label{eq:parities}
 \begin{array}{c|cc}
 & B_h(1)& B_h(0)\\ \hline
 h\text{ even} &\dfrac{\Theta_h(1)}{1-p\varpi_h}&\Theta_h(0)\\[6pt]
 h\text{ odd}  &\Theta_h(1)&\Theta_h(0)+p\varpi_h\Theta_h(1).
 \end{array}
\end{equation}
For cubics only two types of nonzero reduction contribute to failure.

\begin{proof}[Proof of~\eqref{eq:cubic}]
The series $L_0(q)=B_2(0)q^2+B_3(0)q^3$ is divisible by $q^2$. Since $2(p+1)>3$, \eqref{eq:Dcop} gives $\mathcal D_0=0$. For the same reason $\Lambda_{j,<3}(0)=0$ for $j\le3$, while $\Lambda_{0,<3}(1)=1$ and $\Lambda_{1,<3}(1)=0$, since $B_0(1)=1$, $B_1(1)=0$ and $\coef_{q}\mathcal N(q)=0$. By~\eqref{eq:parities} and~\eqref{eq:truncation}, in which the terms with $k=1$ and $k=3$ vanish,
\[
 B_3(1)=\Theta_3(1)=(p-1)\varpi_2\bigl(\Lambda_{0,<3}(1)+\Lambda_{1,<3}(1)\bigr)=\frac{p-1}{p^3}.
\]

Any simple rational projective root gives a zero factor in~\eqref{eq:Dcop}. A rational root of multiplicity exactly two leaves a distinct rational linear factor and hence a simple root. A cubic contributing to $\mathcal D_1$ must therefore have either no rational projective root or a triple root. In the first case the affine polynomial has degree three, since infinity is not a root. There are
\[
 \coef_{q^3}\mathcal N(q)=p^3-p^3+p\binom p2-\binom p3=\frac{p^3-p}{3}
\]
monic choices, each of weight one. In the second case the triple root determines the form up to a scalar. There are $p+1$ choices of root, each of weight $B_3(1)$. Restoring the scalars gives
\[
 \mathcal D_1=(p-1)\left(\frac{p^3-p}{3}+(p+1)\frac{p-1}{p^3}\right).
\]
Substituting in $\rho_{2,3}(p)=1-(p^4\mathcal D_0+\mathcal D_1)/(p^8-1)$ and cancelling $p^2-1$ gives~\eqref{eq:cubic}. Evaluation at $p=2$ and $p=3$ gives the two stated fractions.
\end{proof}

\section{Computations and examples}\label{sec:examples}

We describe the exact evaluation of the recursion, compare it with the literature, and give two examples in which the unit classes of values matter.

\subsection{Evaluation of the recursion}
The program in the ancillary files computes $\rho_{m,n}(p)$ in exact rational arithmetic, following Theorem~\ref{thm:B} literally. It computes the factorizations~\eqref{eq:splitting} over $\Rb$ by Hensel lifting, and evaluates $B(\sigma)$ on demand, storing the values.

When a state of degree $h$ is first needed, the program collects the states of degree $h$ reachable from it through the terms~\eqref{eq:samedegree} and solves the corresponding part of the system~\eqref{eq:system} by Gaussian elimination over $\Q$. It discards at once every reduction with a simple root in $\Fp$, which contributes zero, and every reduction without roots when the shift is nonzero, which contributes one.

Tables~\ref{tab:coprime} and~\ref{tab:values} were computed in this way. The ancillary files also implement the formula of Theorem~\ref{thm:A}, and the two programs agree on all entries of Table~\ref{tab:coprime} and, for $m=3$ and $n=6$ at $p=2$ and $p=5$, where $\gcd(d,p(p-1))=1$, also on those of Table~\ref{tab:values}. They reproduce~\eqref{eq:cubic} at $p=2,3,5,7$.

\subsection{Comparison with the literature}
For $m=2$ and $n=4$ the stacky curve is the genus one curve $z^2=f(x,y)$, and $\rho_{2,4}(p)$ is the density $\rho(p)$ of \cite[Theorem~1]{BCF}. There it is shown that $\rho(2)=23087/24528$ and that, for $p\ge3$,
\[
 \rho(p)=1-\frac{4p^7+4p^6+2p^5+p^4+3p^3+2p^2+3p+3}{8(p+1)(p^2+p+1)(p^6+p^3+1)}\eqqcolon R_{\mathrm{BCF}}(p).
\]
The recursion gives $\rho_{2,4}(2)=23087/24528$, and it gives $R_{\mathrm{BCF}}(3)$, $R_{\mathrm{BCF}}(5)$ and $R_{\mathrm{BCF}}(7)$ at $p=3,5,7$. At $p=2$ the unit precision is $b=3$, and the computation uses tables of classes modulo $8$ throughout. At $p=3,5,7$ we have $b=1$ and $\Gamma=\Fp^\times/(\Fp^\times)^2$ of order $2$, so the tables matter there as well.

For $m=3$ and $n=6$, the density $\rho_{3,6}(p)$ is the local density of \cite[Theorem~C]{BK}, and the rational functions $R_1$ and $R_2$ mentioned in the introduction are given in \cite[(C.1)]{BK}. The agreement with $R_2(5)$ and $R_2(11)$ is exact. At these two primes $b=1$ and $\Gamma$ is trivial.

The values of \cite[(5.17), (5.20), (C.20) and (C.21)]{BK} at $p=2$, $3$, $7$ and $13$ differ from ours by about $1.7\cdot10^{-4}$, $3.9\cdot10^{-4}$, $1.2\cdot10^{-8}$ and $7.4\cdot10^{-18}$, respectively. At $p=3$ the unit precision is $b=2$, and at $p=7$ and $p=13$ the group $\Gamma$ has order $3$. At $p=2$, all but $6\cdot10^{-8}$ of the difference comes from the value $2675/4096$ in \cite[Corollary~5.21]{BK}. That value is stated there to be $1-(1-\nu)^3$, where $\nu=5/16$ by \cite[Lemma~5.20]{BK}, whereas $1-(11/16)^3=2765/4096$. The recursion agrees with the latter value, since for $F=x^2y^2(x+y)^2$ over $\mathbb F_2$ it gives $\delta_0(F)=1331/4096=(11/16)^3$.

We also tested the values by sampling random forms with coefficients modulo $p^{60}$. For each form, a search over the residue disks of both charts settles a disk in one of two ways. Either the normalized polynomial on the disk has a simple root modulo $p$, which lifts by Lemma~\ref{lem:newton}, or it is constant modulo $p^{2v(m)+1}$, in which case the valuation and the class of the unit part of every value are known. This search uses neither the disk states nor the unit precision $b$, and it settled every sampled form.

With $8\cdot10^6$ samples the search gives $0.995507\pm0.000024$ for $\rho_{3,6}(2)$ and $0.990574\pm0.000034$ for $\rho_{3,6}(3)$, in agreement with Table~\ref{tab:values} and not with \cite{BK}. We sampled $10^6$ forms in each of the further cases $\rho_{2,2}(2)$, $\rho_{2,4}(2)$, $\rho_{2,6}(2)$, $\rho_{4,2}(2)$, $\rho_{4,4}(2)$, $\rho_{3,3}(2)$, $\rho_{3,3}(3)$, $\rho_{2,4}(3)$, $\rho_{2,6}(3)$, $\rho_{4,4}(3)$, $\rho_{4,4}(5)$ and $\rho_{3,3}(7)$, and in the coprime cases $\rho_{3,4}(2)$, $\rho_{4,3}(2)$, $\rho_{5,3}(2)$, $\rho_{2,7}(3)$, $\rho_{3,4}(3)$, $\rho_{5,3}(3)$, $\rho_{3,5}(5)$ and $\rho_{5,2}(7)$. All estimates lie within two standard errors of the exact values. The sampling program is included in the ancillary files.

\subsection{Joint failure and unit classes}
When $\Gamma$ is nontrivial or $b>1$, the unit digits of the values matter even for forms with no projective root modulo $p$. The first example shows that the conditional failure probabilities of the residue disks then need not multiply, which is why disk states carry a table.

\begin{example}\label{ex:joint}
Let $(p,m,n)=(2,2,4)$ and $F=x^4+x^2y^2+y^4$, so that $b=3$. Let $g$ be a uniform lift of $F$. For each of the three points of $\mathbb P^1(\mathbb F_2)$, the probability that no primitive pair reducing to it gives a solution of $z^2=g(x,y)$ is $5/8$. The probability that no primitive pair at all gives a solution is $\delta_0(F)=63/256$, which differs from $(5/8)^3$.
\end{example}

\begin{proof}
Since $F$ has no root, every value of $g$ at a primitive pair is a unit. The squares of units modulo $8$ are all $1$, so $\Gamma=(\Z/8\Z)^\times$, and by Lemma~\ref{lem:charts} a point of $\mathbb P^1(\mathbb F_2)$ gives a solution exactly when some pair~\eqref{eq:charts} reducing to it has value congruent to $1$ modulo $8$. These values modulo $8$ depend only on the class of $g$ modulo $8$ and on the pair modulo $8$, so each point involves four pairs. Enumerating the $2^{10}$ classes of $g$ modulo $8$ that reduce to $F$ gives the stated probabilities. The joint value agrees with the product of Lemma~\ref{lem:projective}, evaluated by the ancillary program.
\end{proof}

The second example shows that, when $p\mid d$, the reduction of a form modulo $p$ need not determine its conditional failure probability.

\begin{example}\label{ex:wild}
Let $(p,m,n)=(3,9,6)$ and $\Psi(x,y)\coloneqq x^2+y^2$. The coefficient classes $\Psi^3$ and $4\Psi^3$ modulo $9$ agree modulo $3$. Every lift of the first class has a primitive solution, whereas every lift of the second fails.
\end{example}

\begin{proof}
At a primitive pair at least one of the two squares is $1$ modulo $3$ and the other is $0$ or $1$. Thus $\Psi$ is a unit. Cubing $\pm1+3t$ shows that every unit cube is $1$ or $8$ modulo $9$. The values in the two coefficient classes therefore lie in $\{1,8\}$ and $\{4,5\}$ modulo $9$, respectively. Every element of $U^9U^6=U^3$ is a cube, so no lift of the second class can succeed.

For any lift of the first class the value at $(1,0)$ is $1+9\varsigma$ for some $\varsigma\in\Z_3$. It is a cube, since
\[
 (1+3t)^3=1+9(t+3t^2+3t^3)
\]
and the equation $t+3t^2+3t^3=\varsigma$ has a simple root $t\equiv \varsigma\pmod3$ that lifts by Lemma~\ref{lem:newton}. The value has valuation zero and $d=\gcd(9,6)=3$. By Lemma~\ref{lem:charts} a unit multiple of $(1,0)$ gives a ninth power.
\end{proof}

\end{document}